\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\providecommand{\mathscr}{\mathcal}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An obstruction to finite-ramp curvature reconstruction with a rough common scalar potential},pdfauthor={Lin Tao}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\title{An obstruction to finite-ramp curvature reconstruction with a rough common scalar potential}
\author{Lin Tao\\{\small Independent Researcher, Shanghai, China}}
\date{December 31, 2026}
\DeclareUnicodeCharacter{B1}{\ensuremath{\pm}}
\DeclareUnicodeCharacter{B2}{\ensuremath{{}^2}}
\DeclareUnicodeCharacter{B3}{\ensuremath{{}^3}}
\DeclareUnicodeCharacter{2074}{\ensuremath{{}^4}}
\DeclareUnicodeCharacter{394}{\ensuremath{\Delta}}
\DeclareUnicodeCharacter{3B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{3B2}{\ensuremath{\beta}}
\DeclareUnicodeCharacter{3B3}{\ensuremath{\gamma}}
\DeclareUnicodeCharacter{3B4}{\ensuremath{\delta}}
\DeclareUnicodeCharacter{3B7}{\ensuremath{\eta}}
\DeclareUnicodeCharacter{3BD}{\ensuremath{\nu}}
\DeclareUnicodeCharacter{3C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{3C3}{\ensuremath{\sigma}}
\DeclareUnicodeCharacter{3C7}{\ensuremath{\chi}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{221E}{\ensuremath{\infty}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\begin{document}
\maketitle
\begin{abstract}
We study finite predetermined measurements of a calibrated scalar-wave ramp in a stationary spherical optical geometry. Two masses and the lowest nonzero angular channel share one unknown continuous bounded scalar potential in each world. All three exact continuous records can distinguish the geometry, but the corresponding finite-record risk with unknown reference potential need not approach the known-reference sampling rate. We exhibit one fixed admissible \(C^{2,1}\) prior with strict geometric and material slack, a fixed positive mass gap, and raw noise \(D^5\), where \(D=(n+1)^{-1}\). For every three-list menu with at most n samples per list there exist two physical worlds with all tagged ramp readings within twice the noise budget and a true Ricci scalar separation at least \(cD^{11/12}\). The menu is arbitrary and may contain arbitrarily close clusters. The construction uses a local rank-zero coefficient profile, a coherent reference command with exact gap moments, genuine causal nonlinear inversion of the reference, a smoothed relative geometric lift, and a terminal transfer estimate which permits fixed collars without a derivative cap on the nuisance. This contradicts the putative \(O(D)\) risk on that slice. It is not a sharp minimax classification and does not settle exact zero noise.
\end{abstract}
\section{Introduction}\label{introduction}

A common rough material potential can change what finite readings
disclose about physical geometry, even when continuous calibration is
injective. The three-channel experiment in \cite{taoC}
establishes a gap-uniform full-prior finite-record bracket with sampling
terms \(D^\alpha\) and \(D^{2\alpha/(4+\alpha)}\), respectively, and
obtains a faster upper bound for a fixed known reference, matching in
the constant-reference restriction with slack. Here the question is
whether the fast reference-known rate can hold without reference
knowledge, even at a fixed gap and very small absolute noise.

We answer negatively on a fixed wide geometry prior. It suffices to
compare physical worlds with the same admissible noisy observations for
every specified fixed menu. At \(\alpha=1\),
\(\Delta=1/2\) and \(\delta=D^5\), the proposed scale
\(D+(\delta/\Delta)^{1/5}\) is comparable to D. Our lower bound has power
eleven twelfths. The reduced reference potentials genuinely differ, with
one scalar per world, unlike a construction confined to a fixed
reference.

For comparison, \cite{taoE} concerns a stationary cylindrical
charged-wave problem, with different geometry and observable. Its exact
finite-tag lower proof in the canonical five-channel experiment uses
conformal retuning and the antipodal theorem on a cube boundary. In the
present experiment the needed lower is larger than the ordinary
separated-cell sampling scale: the proof creates a mesoscopic coherent
signal while protecting arbitrary microscopic node lists. Neither the
cylindrical theorem nor continuous-record uniqueness is a finite-menu
result of this form. The analysis below uses the true time-domain wave
equation, not additional derivative or spectral measurements.

The construction first specifies a positive monotone primitive profile
with a local row determinant zero. The reference command is designed
after the menu is chosen, using periodwise weighted moment projection
and gapwise corrections. A causal second-kind equation then prescribes
reference traces; an actual nonlinear geometric lift realizes the modal
records with small discrepancy. Finally an even comparison and a
linearized prefix transfer show that the cutoff to the calibrated right
collar costs only the allowed raw noise.

The boundary-control construction for the half-line wave equation in
\cite{mikhaylov}, Section 3, expresses the propagating front and
causal tail and concerns a dynamical response operator. We exploit the
same finite-speed geometry but ask a quantitatively different
finite-list question for one prescribed ramp. Partial
Dirichlet-to-Neumann counterexamples for Lorentzian metrics in
\cite{liimatainen} have different geometric and observation
hypotheses. The weighted optical-coordinate radial null-Ricci integral
in \cite{taoC05} is also distinct from the supremum loss of the
actual Ricci scalar considered here, and is studied there with
continuous records. These comparisons delimit the data and target; none
asserts a general impossibility of inverse reconstruction.

The theorem is deliberately a sufficient obstruction, not a claim of the
optimal power. More ambitious tight-prior or all-gap classifications and
zero-noise aliases are different mathematical questions.

\section{Physical experiment, fixed prior, and
theorem}\label{physical-experiment-fixed-prior-and-theorem}

We work with the calibrated optical-coordinate geometry:
\[
 ds^2=A(x)^2(-dt^2+dx^2)+r(x)^2d\Omega^2,
 \quad x\in[0,L],\quad r_0=R+x .
\] The fields are positive and \(C^{2,1}\),
with fixed bounds and Lipschitz second-derivative seminorm; here
alpha=1. They equal the exact flat geometry on the collars. A single
continuous bounded V occurs in all three channels within each world,
with \(\mu_0+V>0\); no common modulus or derivative constraint.
The actual radial equation is \[
 w_{tt}-w_{xx}+q_iw=0,\quad
 q_0=r''/r+b(\mu_0+V),\quad q_M=q_0+\Delta b,\quad
 q_J=q_0+2c,\quad b=A^2,c=A^2/r^2.
\] Use zero past and no
incoming waves, the Dirichlet ramp \(f(t)=t\) on
\([0,2L]\) followed by a compact taper, and the measured
residual \(F\); its physical normal conversion is the
same as the calibrated experiment of \cite{taoC},
\(w_x(0,t)=R M(t)+f(t)/R\), \(F=w_x(0,t)+f'(t)\). We use the half-time
S(q)(y)=F(q)(2y). Actual F(0+)=0 is known. The target is actual scalar
curvature in supremum loss on the specified interior interval. For
clarity the physical scalar is \[
 S_g=\frac{2}{r^2}-A^{-2}\left(2(\log A)''+4\frac{r''}{r}+2\left(\frac{r'}r\right)^2\right).
\] The unknown
potential is common to the three rows but may differ between competing
worlds. For a fixed prior \(\mathcal P\), \(\mathcal R_n(\delta,\Delta;\mathcal P)\)
denotes the infimum over deterministic predetermined menus and
estimators of their worst-case error, with absolute error at most
\(\delta\) in each recorded scalar. Every legal menu consists
of at most \(n\) actual scalar values per row at
arbitrary predetermined times in \([0,2L]\). Throughout,
\(D=(n+1)^{-1}\) and \(z=\delta/\Delta\). All sup norms below refer
to the indicated fixed interval or causal triangle.

For definiteness fix once and for all the following \textbf{legal
instance}: \[
 R=1,\quad L=4,\quad l_-=l_+=1/4,\quad
 \mu_0=1,\quad \Delta_0=1,\quad\Delta_*=1/2,\quad
 O_{\rm target}=[1.9,2.15].
\] All of these are fixed independently of
n.~This explicit instance avoids any unstated layout assumption. The
following smooth, fixed midpoint and numerical caps are frozen by a
constructive definition.

Let \(x_*=2\), \(Y_{\mathrm{flat}}(x)=2x/(1+x)\), and
\(X_{\mathrm{flat}}(x)=2x\). On a small interval centered at
\(x_*\), set \(X(x)=4+8(x-2)\) and solve
\[
 Y=X\varrho,\quad
 4X\varrho'=2(\varrho X'(0)-Y'(0))+X^2(\Delta_*\varrho-2\varrho^2),
 \quad\varrho(2)=1/3,\quad X'(0)=Y'(0)=2 .
 \tag{1}
\] The constants at 0 in (1) are the \textbf{flat
collar} slopes, not derivatives of an extrapolation of the local affine
formula. At the center \(\varrho'=-2/9, Y'=16/9>0\); both primitives are
strictly increasing on a fixed small interval by ODE continuity. Glue
\textbf{increasing} X,Y separately to their flat primitives outside the
fixed patch (1.99,2.01). One explicit prescription is to choose a small
dyadic inner radius for which the local increasing germs have positive
remaining primitive increments to their outer flat endpoint values on
both sides. Take smooth positive derivative interpolants equal to the
required derivatives on still shorter endpoint subintervals, a small
positive interior floor, and one nonnegative smooth interior bump of
positive integral times the unique positive coefficient realizing the
remaining integral. The endpoint radii and floor can be chosen
dyadically until their cost is less than half the remaining increment; a
fixed positive bump and a fixed flat-ended smooth interpolation suffice.
This defines fixed smooth functions, no n or menu dependence. Set
\[
 \bar b=X'/2,\qquad \bar c=Y'/2,\qquad
 \bar A=\sqrt{\bar b},\quad \bar r=\sqrt{\bar b/\bar c}.
\] These are strictly positive, match the prescribed
geometry outside the patch, and equal the flat \textbf{primitives} there
with no leftover integration constant. Choose the source interval I
centered at 2 strictly inside the common ODE plateau, with a fixed
sufficiently small radius; shrink I once below to ensure the strict
signed visibility. Use a fixed early carrier J contained in (.04,.06)
centered at \(j_c=0.05\) and a neighborhood O of
\(y_*=2.05\) contained within the specified target, after the
entire geometry patch, such that O−I is inside the region where a fixed
carrier cutoff is one. Choose \(T=2.30\) as the start of the
eventual geometry cutoff; all carrier support lies before
\(c_*=0.075\), while \(T-\sup I>2c_*\).

The numerical caps can, for example, be fixed by the exact numbers
obtained from these functions: a common integer cap \(10+\lceil\max(\|\bar A\|_{C^{2,1}}+\|\bar r\|_{C^{2,1}},\|1\|_{C^{2,1}}+\|r_0\|_{C^{2,1}})\rceil\)
for the geometric \(C^2\) norms and for the sum of
second-derivative Lipschitz seminorms, and positive lower bounds equal
to half the corresponding minimum of flat and midpoint fields. These are
fixed finite real/numerical choices; taking any larger integer cap and
smaller positive bounds is equivalent for the witness. Fix
\(V_{\max}=1/2\). The prior contains a genuine open small
collar-preserving flat ball, and a neighborhood of the specified
midpoint. V=0 has strict sup and positivity slack; for lower witnesses
we keep \(\mu_0+V\ge\mu_0/2\). No cap is changed with D. This cap is
deliberately wide enough to contain the plateau; \textbf{nothing below
asserts the plateau fits an arbitrary tight specified cap}.

\begin{theorem}[Every-menu noisy obstruction]\label{thm:obstruction}

On the above fixed legal prior, at \(\Delta=\Delta_*\),
\(\delta=D^5\), there is \(c_A>0\), independent of n
and all menu spacings, such that \[
 \boxed{\mathcal R_n(D^5,\Delta_*;\mathcal P_{\rm wide})
                    \ge c_A D^{11/12}.}                       \tag{2}
\] For every triple
of at most n-tag lists, the proof constructs genuine
\((A^\pm,r^\pm,V^\pm)\) with all three raw tag differences at most
\(2D^5\), actual curvature sup separation at least
\(2c_A D^{11/12}\) (after a harmless constant decrease). The
conclusion holds including arbitrary clustering and unrelated lists.
Thus the proposed \(O(D+z^{1/5})\) is false, since
\(z^{1/5}=\Delta_*^{-1/5}D\) and \(D^{-1/12}\to\infty\). Neither fixed known
\(q_0\) nor extra observations are assumed.

\end{theorem}

The exponent is sufficient to distinguish the unknown-reference problem
from the known-reference rate. No sharpness assertion is made.

\section{Exact relative-response
identities}\label{exact-relative-response-identities}

All equations in this section concern the actual ramp responses, not
derivative observations.

\subsection{The causal two-potential
identity}\label{the-causal-two-potential-identity}

For a continuous reduced potential \(q\) bounded on the
measurement cone, let \(B_q(x,t)\) be its causal single-tail
kernel behind the front. The response to a boundary input is convolution
with \[
 \mathcal C_q(x,t)=\delta_0(t-x)+{\bf 1}_{t\ge x}B_q(x,t).
\] Here \(\delta_0\) is the Dirac
distribution. The front relation is \(B_q(x,x)=-\tfrac12\int_0^xq\), obtained by
balancing the derivative of the step across the front in the wave
equation. Write \(K_q(u,v)=B_q(u-v,u+v)\) and \(a_q(u)=-\tfrac12\int_0^u q\). The zero
boundary trace of the tail and its front datum give the integrated
Goursat equation \[
 K_q(u,v)=a_q(u)-a_q(v)-\int_v^u\!\int_0^v q(\xi-\beta)K_q(\xi,\beta)\,d\beta\,d\xi,
 \qquad 0\le v\le u\le L .
\] Iterating the triangular integrals
gives locally factorially convergent series, with bounded continuous
first partial derivatives from moving the endpoints in this equation. On
any fixed bounded potential ball the series and the first-partial
equations have uniform bounds. Subtracting the equations and applying
the same Volterra series on the causal prefix bounds the kernel
differences by \(C\int_0^y |q-p|\) there. At the measuring boundary the
actual ramp response satisfies \[
 S(q)''(y)=4K_{q,u}(y,y)=-2q(y)-4\int_0^y q(t)K_q(y,y-t)\,dt .
\] This follows by
differentiating the causal convolution of the tail with the ramp; the
free front cancels in the measured residual. Both the residual and its
first derivative vanish at zero. Thus if \(N(q)=S(q)''+2q\),
subtraction gives the prefix bound \[
 |N(q)(y)-N(p)(y)|\le C\int_0^y |q(t)-p(t)|\,dt.
\] These are
analytical identities, not extra measurement channels.

For smooth potentials, the convolution Wronskian \(W=\partial_x\mathcal C_q*\mathcal C_p-\mathcal C_q*\partial_x\mathcal C_p\)
obeys \(\partial_x W=(q-p)\mathcal C_q*\mathcal C_p\), since time derivatives commute with
convolution. At the boundary \(W*f=F(q)-F(p)\); a terminal spatial
point past \(L\) contributes nothing before
\(2L\), by front support. Therefore \[
 S(q)(y)-S(p)(y)=-\int_0^y(q-p)(x)\,\mathsf W(y,x)\,dx ,
 \quad \mathsf W(y,x)=(\mathcal C_q*\mathcal C_p*f)(x,2y).
\]
In the last expression convolution is only in physical time. Splitting
the two Dirac fronts and the two ordinary tails gives the displayed
integrated-tail formula below. The diagonal values are
\(\mathsf W(y,y)=0\) and \(\mathsf W_x(y,y)=-2\). Its fixed-output second
derivative is bounded by the explicit integrated identity (4) below,
which contains only bounded input factors. Smooth uniform approximation
of each continuous potential gives the closed-triangle identities in the
limit by the preceding first-partial bounds. If \(H=P_2(q-p)\),
with \(P_j\) the anchored \(j\)-fold
primitive at zero, integration by parts twice, keeping the diagonal
contribution, gives \(S(q)-S(p)=-2H-\int_0^y H(x)\mathsf W_{xx}(y,x)\,dx\). No uniform smoothness of the
unknown potentials has been assumed.

\subsection{The relative-row
decomposition}\label{the-relative-row-decomposition}

Use anchored primitives \(P_j\), \(D_i=S(q_i^+)-S(q_i^-)\),
\(H_i=P_2(q_i^+-q_i^-)\), \(G_i=P_2(v_i^+-v_i^-)\), where \(v_M=b,v_J=c,\eta_M=\Delta_*,\eta_J=2\).
The exact convolution Wronskian gives \(D_i=-(2I+\mathcal A_i)H_i\),
\(\mathcal A_iH(y)=\int_0^y J_i(y,x)H(x)dx\). Here the operator symbol \(I\)
denotes the identity. Distinguish the Wronskian kernel
\(J_i\) from the carrier interval J. \(H_i=H_0+\eta_i G_i\),
normalized residual \(r_i=(D_i-D_0)/\eta_i\), and exact history equation
\[
 r_i=-2G_i-\mathcal A_iG_i-B_i^{\rm hist},\quad
 B_i^{\rm hist}=L_i*H_0,\quad L_i=(J_i-J_0)/\eta_i .
 \tag{3}
\] A star between two triangular kernels integrates
over \(x\le t\le y\). Causal inversion of the bounded kernel is
Volterra inversion, so the sup size of the whole clean trace contrast is
comparable to the sup size of its anchored double primitive, uniformly
on a bounded potential ball.

We derive the lower-order resolved identity required by the smoothed
causal lift. No high-order derivative estimate of arbitrary continuous
potentials occurs.

On the lag coordinate \(h=y-x\) use \(A_1(t)=K_q(x+t,t), C_1(t)=K_p(x+t,t)\) for
the two physical potentials of a channel, \(U=K_{q,u},Z=K_{q,v},U_1,Z_1\)
similarly. A subscript 0 on a lag function denotes value at lag zero.
\(I_h\) is one anchored lag primitive; convolution in the
next three displays is in lag. The exact integrated tails of the
convolution Wronskian give \[
 \mathsf W=2h+4I_h^2(A_1+C_1)+8I_h^2(A_1*C_1),\quad
 J=\mathsf W_{xx}=(q(x)+p(x))\mathsf W+J^r .
\] Indeed, for a single
tail the second fixed-y x derivative is \((I_h^2 A_1)_{xx}=A_1(0)+I_h Z-hU(0)-I_h^2 K_{q,uv}\). For the
pair product the second derivative is \[
 A_1*C_1-I_h(U*C_1+A_1*U_1)
 +I_h^2(2U*U_1-K_{q,uv}*C_1-A_1*K_{p,uv})
       -U(0)I_h^2 C_1-U_1(0)I_h^2 A_1 .
\] Use
\(U(0)=-q(x)/2\), \(K_{uv}(x+t,t)=-q(x)K(x+t,t)\) and the analogous p
identities. This groups the \textbf{complete} direct q(x)+p(x) factor,
leaving \[
 J^r=4(A_1(0)+C_1(0)+I_h(Z+Z_1))
     +8[A_1*C_1-I_h(U*C_1+A_1*U_1)+2I_h^2(U*U_1)] .
 \tag{4}
\] Outer differentiation yields
\[
 \begin{aligned}
 J^r_y&=4(Z+Z_1)+8[A_1(0)C_1+Z*C_1-A_1*U_1+2I_h(U*U_1)],\\
 J^r_{yy}&=4(Z'+Z_1')+
 8[A_1(0)Z_1+ZC_1(0)+Z*Z_1+U*U_1].
 \end{aligned}                                                    \tag{5}
\] For the second formula use the lag derivatives
\(A_1'=U+Z, C_1'=U_1+Z_1\) and the endpoint differentiation of convolution, so
no term with an unintegrated \(U_1'\) survives. These
identities hold first for smooth q, p and then in the
integrated/distributional sense by continuous approximation. The regular
pieces \[
 \begin{aligned}
 U&=-q(x+t)/2+U^r,\
 U^r&=-\int_x^{x+t}q(s)K_q(x+t,x+t-s)ds,\\
 Z&=q(t)/2+Z^r,\
 Z^r&=\int_0^t q(s)K_q(t,t-s)ds-
             \int_0^x q(s)K_q(s+t,t)ds
 \end{aligned}                                                    \tag{6}
\] are bounded Lipschitz in (x,t), with bounded
continuous first partials where needed from the first Goursat
derivatives; the integration keeps the rough potential's argument fixed.
Smooth coefficient differences of the offsets preserve this bound, at
our fixed positive gap.

Set \(X_i=P_1(v_i^++v_i^-)\), \(V_{i,\nu}=P_1v_i^\nu\), \(a_i=-2X_i\),
\[
 k_i=2[(v_i^++v_i^-)(0)+(v_i^++v_i^-)(y)]+\eta_iX_i^2,
 \qquad d_i=a_i'-k_i .
\] The diagonal \(J(y,y)=-2P_1(q+p)(y)\) and
\(J_y(y,y)=2[q(0)+p(0)+q(y)+p(y)]+[P_1(q+p)]^2\) follow by evaluating (4),(5) and
\(\mathsf W_y(y,y)=2\). In particular the normalized diagonal first
derivative subtracts the mixed reference term exactly. Define
\[
 K_e=L_{i,y}-a_i(y)J_0/2,\quad
 M_i+\tfrac12 M_i*J_0=K_e .
\] Differentiating (3)'s history and using
\(H_0=-D_0/2-J_0*H_0/2\) gives \((B_i^{\rm hist})'=-a_i D_0/2+Z_i^{\rm hist}\), \(Z_i^{\rm hist}=-M_i*D_0/2\).
For \(\mathsf W_{rel}=(\mathsf W_i-\mathsf W_0)/\eta_i\), set \[
 N_i=\mathsf W_{rel,y}-a_i\mathsf W_0/2,\quad
 K_e=(q_0^++q_0^-)(x)N_i+R_i,
\] where
\[
 R_i=(v_i^++v_i^-)(x)\mathsf W_{i,y}+
       (J_i^r-J_0^r)_y/\eta_i-a_i J_0^r/2.
\] \(N_i\) has zero value and zero first
spatial derivative on the diagonal; its second x derivative is
\(K_e\). Twice differentiating \((M_i*\mathsf W_0)/2\) gives
\(K_e\) with the same two zero conditions
(\(\mathsf W_{0,x}(x,x)=-2\)), so \(N_i=M_i*\mathsf W_0/2\). Exact cancellation of
the common rough spatial multiplier then yields \[
 M_i=R_i-M_i*J_0^r/2.                                         \tag{7}
\] By
(4)--(6), \(R_i\) and \(J_0^r\) are spatially
Lipschitz and bounded. One may hold the lag fixed while varying x: each
rough shifted potential in an integral is held fixed by changing
integration variable to its argument. In the integrated double products
there are independent integration variables for the two rough factors,
and changing both only moves bounded polygon edges. In a normalized
difference any naked derivative of the outer lag value cancels to the
smooth \(v_i\) derivative. Thus (7) gives bounded
\(M_i\) and bounded spatial first partial. Its diagonal
equals \(k_i\).

For the next needed output-Lipschitz bound we explicitly identify the
only naked lag terms of its y derivative. Differentiate the regular
resolvent (7). The resulting equation is \(M_{i,y}+M_{i,y}*J_0^r/2=R_{i,y}-k_i(y)J_0^r/2\), with
bounded left solution. Differentiate \(Z^r\) in lag in (6),
splitting \(K_u+K_v\) into its two bare factors and the regular
pieces. The lag-naked term is \(-[P_1 q(h)+P_1q(x)/2]q(h)\); the remaining bare
products are \(\frac12\int_0^h q(t)q(h-t)dt+\frac12\int_0^x q(t)q(t+h)dt\). In a species difference of such
products at least one factor is the smooth offset v. Changing the
variable of the other (rough) factor proves Lipschitz regularity in x at
fixed y. The remaining integrands involve \(U^r,Z^r\), which
have the bounded first partials in (6); the same change-of-variable rule
handles each rough factor there. In (5) the normalized single-tail
contribution to the bare \(q_0^\nu(h)\) coefficient is
\(-4V_{i,\nu}(h)-2V_{i,\nu}(x)\), the two product endpoints add
\(-2V_{i,\mathrm{other}}(x)\), and \(-a_iJ_{0,y}^r/2\) contributes
\(+2X_i(y)\). The other two convolution products of (5) have one
smooth offset or regular factor after species subtraction and bounded
moving limits; in the once-integrated unnormalized products the bare
factors have independent integration variables. Endpoint normalized q'
cancels to the smooth v' term. The outer derivatives of
\(\mathsf W\) used here are bounded through the required first
spatial derivative by the integrated tail formula. Finally the
differentiated resolvent term \(-M_y*J_0^r/2\) is Lipschitz in x by
(7) and bounded \(M_y\). In this expansion no derivative of
an arbitrary potential is bounded. We have proved \[
\begin{aligned}
 M_{i,y}&=\sum_\nu B_{i,\nu}(y,x)q_0^\nu(y-x)+U_i(y,x),\\
 B_{i,\nu}&=2[X_i(y)-X_i(x)]-4V_{i,\nu}(y-x),\quad
 \|U_i\|+\operatorname{Lip}_x U_i\le C.
\end{aligned}                 \tag{8}
\]
All statements are at the fixed positive gap, which suffices. Smooth
approximation preserving the geometric offsets verifies the same
integral identities for continuous \(q_0\). Integrate (8)
in y from x and differentiate in x, transferring the derivative of
shifted \(q_0\) onto the integration variable. Since
B(x,x)=0, the only nonintegrated \(q_0\) contribution is
\(-B(y,x)q_0(y-x)\); the remaining terms (\(k_i'-U_i(x,x)\),
integral of \(U_{i,x}\), and integrals of
(\(B_y\)+\(B_x\))\(q_0\)) are
bounded and Lipschitz in output y. Integrate \(Z_i^{\rm hist}\)
against \(D_0=P'\), where P=P1 D0. This proves the full value
equation \[
 \begin{aligned}
 B_i^{\rm hist}&=-a_iP/2+\tfrac12 P_1(d_iP)+P_1 S_i[P]+P_1\mathcal L_iP,\\
 S_i[P]&=-\tfrac12\sum_\nu\int_0^yB_{i,\nu}(y,x)q_0^\nu(y-x)P(x)dx,\\
 \|\mathcal L_iP\|+\operatorname{Lip}_y\mathcal L_iP&\le C\|P\|,\quad
 \|(\mathcal A_iG_i)''\|\le C(\|G_i\|+\|G_i'\|).
 \end{aligned}                                                   \tag{9}
\] For the last inequality differentiate
(4),(5) twice in y against \(G_i\); the sole bare lag
derivative \(2(q'+p')(y-x)\) is integrated by parts in x, leaving
\(G_i'\) and bounded endpoints. The diagonal derivative
uses the primitive of q+p, bounded. These are the only history
derivative estimates needed for the fixed-point proof. In particular no
fourth-derivative estimate of an unsmoothed history is needed.

\section{The plateau and the all-menu coherent reference
command}\label{the-plateau-and-the-all-menu-coherent-reference-command}

\subsection{Zero determinant and visible
scalar}\label{zero-determinant-and-visible-scalar}

In the midpoint of the symmetric geometry charts choose
\(v_i^\pm=\bar v_i\pm G_i''/2\). Then
\(X_i\),\(k_i\),\(a_i\),\(d_i\)
in (9) are \emph{fixed} by the midpoint, not adjusted by the unknown
contrast. Algebra gives for \(X=X_M,Y=X_J\), \[
 a_M d_J-a_J d_M=8XY'-8YX'+4XY'(0)-4YX'(0)
                       +4XY^2-2\Delta_*YX^2 .
\]
Its vanishing is exactly (1), and \(d_M<0\) on the plateau by
positive density. Hence \(\ell(x)=a_M(x)/d_M(x)>0\) is smooth on I, and
\(d_i\ell=a_i\) for both species there. This \(\ell\)
denotes a coefficient, not source width or harmonic degree. In
particular the two local value equations are rank-one on the true
midpoint.

Before varying n, fix the midpoint reference and species means
\[
 Q_0=\bar r''/\bar r+\bar b[\mu_0+\beta_c\chi_J(x)\cos((y_*-x)/h)],
 \qquad Q_i=Q_0+\eta_i\bar v_i .
 \tag{10}
\] Here \(\beta_c>0\) is a sufficiently small
fixed carrier amplitude (e.g.~below 1/16), h is chosen shortly. The
noncarrier parts \(Q_i^s\) are fixed smooth functions. Only
the legal common scalar potential is modulated on J; the geometry is
flat there. At \(x=x_*, y=y_*\), the primitives X,Y and their lag
values are exactly flat, by (1) and the compact patch returning to the
flat primitives. Thus \(\bar B_M=0\) and \[
 \bar B_J(y_*,x_*)=4(y_*-x_*)
 \left[\frac1{(R+x_*)(R+y_*)}-\frac1{R(R+y_*-x_*)}\right]<0 .
\] The
highest two-jet coefficient row of the \textbf{true Ricci scalar}
expressed in positive b,c is \((-3/b^2,2/(bc))\), obtained by
substituting \(A=\sqrt b\), \(r=\sqrt{b/c}\) into the
supplied scalar formula. The remaining terms depend smoothly on the
lower jets. Hence its projection onto the midpoint carrier coefficient
is strictly nonzero at the centers. Fix I and O sufficiently small that
the signed projected source weight (evaluated at \(y_*\))
has a strict common sign on I, and O−I is in the plateau of the carrier
cutoff. The observation output O is after the geometry patch. This
verification uses the real metric observable, not an arbitrary
coefficient functional.

\subsection{Menu union, period moments, exact nodal reference
zero}\label{menu-union-period-moments-exact-nodal-reference-zero}

Put \(D=(n+1)^{-1}\), choose a small constant \(\gamma>0\)
and choose the following variable-wavelength scales with
\[
 \lambda_{\rm amp}=D^{2/3},\qquad e=\gamma D^{2/3},
 \qquad h=(D^{2/3}D^3)^{1/4}=D^{11/12},\qquad eD^3=\gamma h^4.
 \tag{11}
\] In particular \(h/D\to\infty\) as
\(n\to\infty\). No parameter depends on observed data.

Given any legal fixed triple of lists, take the union of the ≤3n tags in
half-time y that lie in I. Include all endpoints of I, a virtual mesh
with maximal gap O(D), and carrier period boundaries (period 2πh);
remove duplicates. There are O(1/D) subgaps: this count includes
possibly enormous multiplicity of nearly coincident times, which only
reduces the distinct lengths. The total length of gaps shorter than
\(c_dD\) is at most C \(c_d\), with fixed
constant from the global count. Choose \(c_d>0\) small
compared to \textbar I\textbar{} and freeze those gaps; discard
incomplete periods of total O(h). On each remaining gap place a fixed
rescaled nonnegative smooth compact interior bump with fixed positive
fractional integral, hence mask m between zero and one, with derivatives
controlled by its width ≥\(c_dD\). The total mask integral
in complete periods is a fixed positive fraction of \textbar I\textbar;
discard periods whose mask integral is below a suitably small fixed
fraction of their length. The retained mask integral still has a strict
positive lower bound independent of n and menus.

On each retained complete period define p' by \[
 p'=eD^3 m(x)[\cos(x/h)-\Pi_{m,M}\cos(x/h)] ,
 \tag{12}
\] where
\(\Pi_{m,M}\) is the weighted polynomial projection of degree M
in the scaled period coordinate; use M=8. Anchor p at zero at the period
left endpoint, reset to zero at right (the zero-th moment vanishes),
zero on discarded periods. The Gram inverse is uniformly bounded: a
sequence of normalized coefficient polynomials cannot have energy
tending to zero against densities ≤1 with a fixed fraction of mass; by
polynomial compactness a nonzero limiting polynomial would need zeros on
a set of positive measure. This is impossible. The cosine residual
energy likewise has a uniform strict lower bound because a nonzero
analytic cosine-minus-polynomial residual cannot vanish on positive
measure. Phase at the period boundary can be fixed or varied over its
compact circle without weakening the argument. Thus
\(\|p\|_\infty\le CeD^3h\), \(\|p^{(j)}\|_\infty\le C_jeD^{4-j}\) for fixed
\(j\ge1\), p' moments through M vanish on each retained
period.

Set \(\widetilde P=p+\ell p'\). On retained subgaps define P by a smooth
flat-ended interpolation of the endpoint p values and add a scaled
interior bump times a degree-(\(m_0\)−1) polynomial to give
exact ordinary moment equality of P and \(\widetilde P\) through
order \(m_0\)−1 on that gap. Use \(m_0\)=6.
The coefficient matrix is the fixed positive bump weighted monomial Gram
matrix on {[}0,1{]}, hence invertible with constants independent of
actual gap length ≥\(c_dD\). The correction coefficients are
bounded Ce\(D^3\) by scaling. On frozen gaps and discarded
periods \(P=p\) (constant within each such gap). This
yields \[
 P\in C_c^\infty(I),\quad P'=0,\quad P=p\text{ at every tag in }I,\quad
 \|P^{(j)}\|\le C_j eD^{3-j}.
 \tag{13}
\] In particular the source remains smooth even
when arbitrarily small positive gaps occur; those gaps are frozen rather
than rescaled. There is no assumption about the local source density of
the original menu. Every reference tag outside I also has
\(P'=0\).

For fixed smooth source weight w on I, moment cancellation gives
\[
 \left|\int_I w P\right|+\left|\int_I wp\right|
   \le C_w eD^3(h^M+D^{m_0}).                                \tag{14}
\] For \(\int wp\) integrate against an
antiderivative of w and use the exact reset moment conditions on p'; for
\(\int w\ell p'\) Taylor on each period through degree M. Both errors
sum lengths, not counts. The remaining P−\(\widetilde P\) error
follows by Taylor on each gap through degree \(m_0\)−1,
using gap length O(D) and (13).

For the oscillatory signed weight from Section 4.1, with sign chosen
positive, denote it by w. On each retained period freeze
w\(\ell\) at one point and use the exact weighted projection
to see that \(\int w\ell p'\cos(x/h)\) is ≥\(ceD^3\) in total; the
relative variance margin is fixed and the weight freezing error
O(e\(D^3\)h) tends to zero. The p term costs
O(e\(D^3\)h). The gap Taylor error for \(w e^{ix/h}\)
is \(CeD^3(D/h)^{m_0}=o(eD^3)\). Hence the actual P retains a Fourier projection
\[
 \left|\int_I w(x)P(x) e^{ix/h}dx\right|\ge c eD^3.           \tag{15}
\] This proves a menu-independent coherent source;
arbitrarily small gaps do not reduce the available total measure of good
periods, or any constant. The construction of I, midpoint, wavelength
and carrier was fixed before selecting P based on the predetermined
menus.

\subsection{Exact physical reference
inverse}\label{exact-physical-reference-inverse}

Prescribe \(D_0=P'\). The exact symmetric inversion around
(10) is \[
 q_0^\pm=Q_0\pm u,\quad
 u=-P'''/4+[N(Q_0+u)-N(Q_0-u)]/4,\quad
 N(q)(y)=-4\int_0^y q(t)K_q(y,y-t)dt .
 \tag{16}
\] For bounded continuous q, the Volterra
difference of its Goursat kernel has sup on the causal prefix bounded by
\(C\int_0^y|q-p|\), directly from successive integrations in the
equation followed by a weighted sup inverse. The same is true of N
differences. Work on a fixed sup ball, clip the perturbations if needed
during iteration; exponential prefix weight gives contraction for (16).
Ordinary Volterra Gronwall and \(\|P'''\|\le Ce\) from (13) give
\(\|u\|\le C e\); choose γ small and D≤1 so clipping is inactive.
The true reference traces obey \(S(q)''=-2q+N(q)\), and both anchored trace
differences and their first derivatives vanish at the origin. Their
difference second derivative from (16) equals \(P'''\); hence
\(D_0\)=P' identically. The solution is continuous and u=0
before I by causality. No condition that u is compact after I was used.
All reference tag equalities are exact.

\section{Exact nonlinear geometric lift with causal
smoothing}\label{exact-nonlinear-geometric-lift-with-causal-smoothing}

We use a fixed-slice smoothing construction, preserving the curvature
rate on (11) and giving small actual nodal discrepancies at
\(\delta=D^5\).

For a legal trial pair of anchored \(G_i\) (zero before I),
put \(q_i^\pm=Q_i\pm(u+\eta_iG_i''/2)\), \(v_i^\pm=\bar v_i\pm G_i''/2\). At this stage
right-collar geometry is not yet cut. The exact shifted term of (9)
splits as \[
 S_i[P]=S_i^{mid}+S_i^{extra},\qquad
 S_i^{mid}=-\int_0^y\bar B_i(y,x)Q_0(y-x)P(x)dx,\quad
 S_i^{extra}=2(G_i'u)*P
 \tag{17}
\] with ordinary causal convolution in the
last identity. Indeed the primitive perturbation in \(B_{i,\nu}\)
is \(\mp2G_i'(y-x)\); summing with Q0±u gives the stated cross term.
This is exact, not a frozen midpoint replacement of the actual kernel.

Let \(T_i=-P_1(k_i p)/2\), \(B_i^{loc}=-a_iP/2+P_1(d_iP)/2\). On I, using
\(d_i\)\(\ell=a_i\) and \(a_i'=d_i+k_i\),
anchored integration gives \[
 E_i^{mesh}:=T_i-B_i^{loc}
       =a_i(P-p)/2-P_1[d_i(P-\widetilde P)]/2 .
 \tag{18}
\] Thus at every actual tag
\(|E_i^{mesh}|\le CeD^{3+m_0}\); \(P=p\) there, and the integral ends
at a gap boundary, so the Taylor moment error applies. It also holds at
tags beyond I. Away from tags this mesh error need not be uniformly
tiny. The proof does not assume that.

Write \(F_i^{reg}=\mathcal A_iG_i+T_i+P_1(\mathcal L_iP)\). Use a causal smoothing operator of width
\(D\): take any fixed smooth signed mollifier supported
strictly in (0,1) with mass one and first moment zero (two separated
smooth bumps give this immediately by a two-by-two system), dilate it to
width D and denote its convolution by \(\mathscr M_D\). Extend the
anchored inputs by zero before I. For F with bounded Lipschitz first
derivative, \[
 \|\mathscr M_D F-F\|\le C D^2\|F''\|,\quad
 \|(\mathscr M_D F)^{(4)}\|\le C D^{-2}\|F''\|,\quad
 \operatorname{Lip}((\mathscr M_D F)^{(4)})\le C D^{-3}\|F''\|.
 \tag{19}
\] These follow by the vanishing first
moment Taylor estimate and moving two or three derivatives onto the
scaled mollifier. The convolution is one-sided causal; it preserves the
initial zero interval, needs no extension beyond L, and imposes no
measuring of a mollified experimental record. It modifies only the
deterministic construction of the two geometry contrasts.

Define the nonlinear geometry map \[
 \Phi_i(G)=-\tfrac12[
       \mathscr M_D F_i^{reg}+P_1 S_i^{mid}+P_1 S_i^{extra}].
 \tag{20}
\] All regular
kernels are evaluated at the \emph{trial physical potentials}. Smoothing
is used only on the derivative-controlled regular part, so the reflected
oscillatory principal part is unchanged.

Use a closed convex set in \(C^2\) of anchored functions
zero before I, with \[
 \|e^{-a_0 y}G_i'\|\le C_1 eD^3,\qquad
 \|G_i^{(4)}\|\le C_4\gamma h,\qquad
 [G_i^{(4)}]_1\le C_5\gamma.
 \tag{21}
\] It is compact in
\(C^2\) by the fixed high-jet and Lipschitz bounds, and is
nonempty (zero belongs). Lower jets bounded from anchoring already make
the trial densities positive, within fixed cap for small γ. In
particular \(\|G_i''\|\le C\gamma h\le Ce\) for D≤1, which suffices for the midpoint
comparison later. Constants in (9) are on a fixed larger cap ball around
the legal midpoint; they can be selected before γ.

Here is the scale check for invariance, for D sufficiently small. From
(9), the bound of P, and \(T_i'=-k_i\)
p/2, \[
 \|(F_i^{reg})''\|\le C(\|G_i\|+\|G_i'\|+eD^3),\qquad
 \|(F_i^{reg})'-(\mathcal A_iG_i)'\|\le CeD^3 .
\] For \((\mathcal A_iG_i)'\) the moving endpoint
and bounded \(J_y\) yield in the exponential norm at most
\(C/a_0\|e^{-a_0y}G_i'\|\) by integration from the origin. Causal convolution
with \(\mathscr M_D\) costs only its fixed L1 norm in that weighted
norm. Choose \(a_0\) large first, then C1 large to absorb
the regular, midpoint and extra first derivative forcing. For the latter
extra term its sup is at most \(C\|G_i'\|\|u\|\|P\|\le C e^3D^6\), and midpoint first
derivative O(e\(D^3\)). Any factor from the fixed
exponential weight is a fixed constant. This gives the first bound in
(21).

Equation (19) now gives the regular fourth derivative O(eD) and
Lipschitz seminorm O(e). The midpoint integrated term has fourth
derivative equal to three output differentiations of
\(S_mid\). Its smooth noncarrier part costs
O(e\(D^2\)) (Bbar(y,y)=0, with at worst P' at an endpoint),
and its carrier part O(e\(D^3\)/h³)=O(γh). For its
Lipschitz bound differentiate one more time: carrier
O(e\(D^3\)/h⁴)=\(O(\gamma)\), and the bounded smooth
baseline costs O(eD) (P'\,' at the endpoint). The carrier is zero near
lag zero, so no bare moving-diagonal carrier term arises. The extra term
transfers up to three and four derivatives onto compact P after the
primitive, costing O(e³\(D^3\)) for the fourth sup and
O(e³\(D^2\)) for its Lipschitz seminorm. Choose C4 after
C1, C5 after C4; eD=o(γh) by (11). Then choose γ small enough for all
geometry and positivity slack. This makes (20) an invariant map of (21)
independently of menu. In particular no unsmoothed derivative estimate
of q at arbitrary V is needed. The output fourth-derivative Lipschitz
bound is exactly the geometric alpha=1 requirement, not a stronger prior
imposed on V.

The map is continuous in \(C^2\): the actual history B in
(3) is continuous in the trial potentials by Goursat inversion; its
regular integrated remainder in (9) is then continuous in sup using the
exact identity and subtracting the other terms. Causal smoothing maps
sup continuity to \(C^2\) continuity for fixed D; the fixed
midpoint and the compact-P convolution extra terms converge through
order two. Thus Schauder gives an \textbf{actual nonlinear fixed point}.
At that point (3),(9),(17)--(20) yield \[
 r_i=E_i^{mesh}+E_i^{sm},\quad
 E_i^{sm}=\mathscr M_D F_i^{reg}-F_i^{reg},\quad
 \|E_i^{sm}\|\le CeD^5 .
 \tag{22}
\] Hence
precursor normalized tag differences have absolute size at most
\(C(eD^{3+m_0}+eD^5)\). This proof never substitutes a linearized response
at the actual fixed point. The remaining physical issue is the right
collar; the unknown precursor geometry need not yet satisfy it.

\section{Full-window terminal control by evenness and exact prefix
transfer}\label{full-window-terminal-control-by-evenness-and-exact-prefix-transfer}

We now estimate the precursor primitive on a fixed terminal region to
allow a physical geometry cutoff. On the amplitude slice (11), it
suffices to prove \(O(e^3D^3+eD^5)=O(D^5)\). We prove this bound directly.

\subsection{Evenness gives the needed actual nonlinear
comparison}\label{evenness-gives-the-needed-actual-nonlinear-comparison}

For a pair with midpoint \(Q_i\) and contrast
\(w_i=u+\eta_iG_i''/2\), let \(\bar J_i\) denote the
identical-midpoint Wronskian derivative. From (21) and anchoring,
\(\|w_i\|\le Ce\). The midpoint derivative \(Q_i'\) is
uniformly bounded on \(x\ge a\)=inf I, because the early
carrier in (10) is over. On that triangle \(J_i\) and its
fixed-output spatial derivative \(J_{i,x}\) are analytic even
functions of \(w_i\) with bounded second Fréchet
derivatives in a fixed sup ball, uniformly in n.~Here is a direct check
(this is the only extra spatial derivative used in the comparison).
Rewrite (4), using \(U=A_1'-Z, U_1=C_1'-Z_1\) and elementary integration by
parts, as \[
 \begin{aligned}
 J^r/8={}&(A_1(0)+C_1(0)+I_h(Z+Z_1))/2+A_1*C_1
       -A_1(0)I_h C_1-C_1(0)I_h A_1+2hA_1(0)C_1(0)\\
 &-I_h(Z*C_1+A_1*Z_1)
 +2[A_1(0)I_h^2Z_1+C_1(0)I_h^2Z]+2I_h^2(Z*Z_1).
 \end{aligned}                                                  \tag{23}
\] For example \(I_h(A_1'*C_1)=A_1*C_1-A_1(0)I_hC_1\);
substituting also \(I_h^2(A_1'*C_1')=A_1*C_1-A_1(0)I_hC_1-C_1(0)I_hA_1+hA_1(0)C_1(0)\) produces precisely (23). When
differentiating (23) at fixed lag in x, \(Z_x=K_{uv}=-q(x)A_1\), and when
moving the lag endpoint, every Z lies under at least one
\(I_h\) and needs no undifferentiated derivative. The
unintegrated A*C derivative uses only bounded first partials. The bare
multiplier in J is \(2Q_i(x)\), unchanged by
\(w_i\) and smooth for \(x\ge a\). Analyticity
and bounded second Fréchet derivatives follow from the Goursat Volterra
inverse and its first/mixed partial integral formulas, including the
differentiated direct term. Exchanging
\(w_i\)→−\(w_i\) swaps
\(A_1\),\(C_1\) and leaves (23) and J
symmetric. It follows without the delicate weak-primitive refinements
that, on the source-separated triangle, \[
 \|J_i-\bar J_i\|+\|J_{i,x}-\bar J_{i,x}\|\le C e^2 .
 \tag{24}
\] These are
derivative-free in the odd contrast. For J value the same bound holds on
the entire triangle because \(Q_i'(x)\) is not involved.
The normalized relative differences also obey it at the fixed positive
\(\eta_i\); uniformity as Δ tends to zero is \textbf{not}
used.

For history comparison use the simple right resolver
\(\mathcal K_i+\mathcal K_i*J_0/2=L_i\) (this is the value resolver, not
\(M_i\) of Section 3). Then \(B_i^{hist}=-\mathcal K_i*D_0/2\). Subtract
the identical-midpoint resolvers; bounded Volterra inversion and (24)
give sup difference O(e²). Differentiate that difference equation once
in x on \(x\ge a\): lower endpoint terms are bounded
differences, all intermediate kernel columns have second argument ≥a,
and every necessary \(J_x\) is bounded/has difference O(e²)
by (23),(24). Thus \(\delta\mathcal K_{i,x}=O(e²)\) there. The diagonal difference
of the resolvers is zero since \(L_i\) diagonal depends
only on the fixed summed geometry. Integrate \(\delta\mathcal K_i\)
against \(D_0=P'\) by parts; P supported on I, the moving
upper endpoint term is zero. This gives \[
 \|B_i^{hist}-\bar B_i^{hist}\|\le Ce^2\|P\|_1\le Ce^3D^3 .
\quad
 \| (\mathcal A_i-\bar{\mathcal A}_i)G_i\|\le Ce^3D^3.
 \tag{25}
\] This is an
\textbf{actual value comparison} for the symmetric reference-inverted
potentials, not a linear solution presented as a nonlinear alias. The
analyticity and evenness of the kernel suffice at the chosen amplitude.
No cancellation of higher rough-energy derivatives is required.

\subsection{Exact terminal source smoothness by prefix
transfer}\label{exact-terminal-source-smoothness-by-prefix-transfer}

We verify the terminal linear midpoint inverse using the actual transfer
of the physical Weyl variation, thus avoiding an unsupported derivative
bound on the oscillatory early carrier. The result gives the required
terminal source-weight estimates.

Extend fixed smooth \(Q_i^s\) smoothly and compactly beyond L
and take the same extension for \(Q_i=Q_i^s+q_c\), with
\(q_c\) the actual bounded rapidly oscillatory carrier
supported in \([0,c_*]\). These extensions are proof devices;
causality gives exactly the observation window. For this calculation
replace the compactly tapered boundary ramp by the causal extension
\(f(t)=t_+=\max(t,0)\) for all real \(t\). The two drives agree on
\([0,2L]\), so their response differences coincide there by causality;
the extension is used only in the Laplace calculation. For half-time Laplace s
the spatial equation is \(-f''+(s^2/4+Q)f=0\), with Weyl m=f'(0)/f(0),
and \[
 \widehat{S(Q)-S(P)}=2(m_Q-m_P)/s^2 .
\] This follows directly from the Laplace
transform of the prescribed physical ramp (time parameter s/2).
Normalize the decaying solutions \(f_i,f_i^s\) alike outside the
two potentials' difference support. They coincide past
\(c_*\). The exact first variation is \(Dm_Q[u]= -\int(f_Q(x)/f_Q(0))^2 u(x)dx\),
obtained by the spatial Wronskian. Hence for perturbations supported
after \(c_*\), setting \(\Xi_i(s)=f_i(0)/f_i^s(0)\),
\[
 DS(Q_i)[u]= \Xi_i^{-2} DS(Q_i^s)[u]
                 \quad\text{in Laplace variables}.           \tag{26}
\] In particular this transfer is exact for the
\emph{linear midpoint kernel}, not for a finite contrast. The inverse of
the linear midpoint response on a trace supported after
\(a>c_*\) is causal, both for the actual and the smooth
potentials, so it follows (26) through the Volterra primitive inverse as
well.

We prove the needed regularity of \(\Xi_i^2\) as a convolution
kernel uniformly in high carrier frequency using bounded-variation
\textbf{finite-prefix transfer}, not a derivative of the carrier. Let
\(T_Q(x,z;s)\) map \((f(z),f'(z))\) to \((f(x),f'(x))\).
For the zero smooth comparison of the finite spatial segment the free
matrix is \[
 P(t)=\begin{pmatrix}
 \cosh(st/2)&2\sinh(st/2)/s\\
 s\sinh(st/2)/2&\cosh(st/2)
 \end{pmatrix}.
\] For t fixed, diagonal entries are compact
measures in delay {[}-\textbar t\textbar/2,\textbar t\textbar/2{]}, the
12 entry is a signed box-kernel measure whose delay derivative is a
bounded measure, the 21 entry is the delay derivative of a compact
measure. Apply spatial ordered Duhamel on an interval of length
\(c_*\) with bounded potential insertions q
\(e_21\). Every non-free factor in the 11 or 22 entry has
one 12 endpoint and intermediate 12 factors; in the 12 entry all
intermediate and both endpoint factors are 12. In the non-free 21 entry
the endpoints are 22 and 11, with intermediate 12 factors. Spatial
simplex volumes bound the total variation series by a constant depending
only on the sup potential cap and \(c_*\); all delay
supports have absolute radius \(\le c_*/2\), since the monotone
subsegment lengths sum to \(c_*\). The delay derivative of
each 12 entry is a bounded finite measure (differentiate a box factor,
including the free box). These estimates hold for forward and backward
transfer, with signs. They use no derivative of potential. Products of
two such transfers have radius ≤\(c_*\); specifically the
first row (d,c) of \(T_{Q_i}(0,c_*)T_{Q_i^s}(c_*,0)\) consists of compact measures,
with delay derivative of c also a compact measure: the only 21
derivative term in d is paired with the differentiable-as-measure 12
entry, and the terms in c all contain a 12 factor. All have uniformly
bounded variation.

Since the decaying suffix solutions coincide beyond
\(c_*\), \[
 \Xi_i(s)=d(s)+c(s)m_{Q_i^s}(s).
\] For smooth
\(Q_i^s\), \(m_{Q_i^s}(s)+s/2\) is the transform of a smooth
causal ordinary kernel (half the smooth actual ramp second derivative),
with fixed-order one-sided derivatives bounded on finite horizons. This
follows from the smooth Goursat equation, or by the smooth Jost Volterra
integral; the zero free term has been subtracted. Thus write
\[
 \Xi_i=\widehat\mu_i+\widehat\nu_i\widehat A_i^s,\qquad
 \operatorname{supp}\mu_i,\operatorname{supp}\nu_i\subset[-c_*,c_*],
\] with uniformly bounded measures
\(\mu_i=d^\vee-c'^\vee/2\) (the derivative in delay is the s multiplier),
\(\nu_i=c^\vee\), and smooth causal ordinary \(A_i^s\).
Squaring shows that the delay kernel of \(\Xi_i^2\) is smooth
with bounded fixed-order derivatives for delay strictly greater than
\(2c_*\): \(\mu_i*\mu_i\) is compactly supported within
that radius, and the other terms are compact measures convolved with
\(A_i^s\) or \(A_i^s*A_i^s\). No derivative of an early
carrier appears. Moreover \(\Xi_i\) is causal with identity
atom and a uniformly bounded ordinary remainder on every fixed finite
horizon. Indeed the normalized Jost amplitude \(j=e^{sx/2}f\)
satisfies \[
 j(x)=1+\int_x^\infty (1-e^{-s(t-x)})Q(t)j(t)dt/s .
\] The ordered iterations of the causal box
kernel give identity plus a bounded causal ordinary kernel, and the
ratio of two such amplitudes at 0 has the same property by the
convolution Volterra inverse. \(\Xi_i^2\) shares that property.
These facts justify all triangular operator compositions even if the
early carrier derivatives are large. Only the finite-segment transfer
entered the signed-delay decomposition.

Let \(\bar R_i=(2I+\bar{\mathcal A}_i)^{-1}\) and \(R_i^s\) its smooth-comparison
counterpart. On inputs supported after a, (26) gives the operator
identity \[
                  \bar R_i=R_i^s\circ(\Xi_i^2*) .
 \tag{27}
\] The factor P2 in the primitive inverse
does not alter the identity: both inverse operators are defined as the
anchored double primitive of the unique linear potential inverse with
the corresponding trace forcing (with common minus sign). Smooth
comparison \(R_i^s\) is identity/2 plus a smooth triangular
Volterra kernel, by ordinary smooth causal Goursat formulas and the
inverse series. Therefore the kernel of \(\bar R_i\), away from
identity, is uniformly smooth in its source variable x for x∈I,
\(y\ge T\). To verify this last inference, split
\(\Xi_i^2\) at a fixed intermediate delay \(>2c_*\)
and strictly \(<T-\sup I\), into its compact short-delay part and
a smooth long-delay part vanishing near zero. In the triangular
composition with \(R_i^s\), the compact short part is
integrated over its entire support; derivatives act only on the smooth
factor. The long part is smooth, including its transition; differentiate
with moving endpoints. This proves bounded derivatives of every fixed
needed source order. The comparison is on the true midpoint with the
early carrier, not on an arbitrary rough terminal potential. The
constants depend on fixed smooth geometry and the length margin, not h
or node spacing. This exact proof checks the terminal source smoothness
actually needed on our fixed positive-gap slice.

\subsection{Apply terminal moments and impose the real right
collar}\label{apply-terminal-moments-and-impose-the-real-right-collar}

Define the linear midpoint primitive inverse of \(D_0\) by
\(\bar H_i=-\bar R_iD_0\). Then \(\bar G_i=(\bar H_i-\bar H_0)/\eta_i\) solves
\( (2I+\bar{\mathcal A}_i)\bar G_i=-\bar B_i^{hist}\) with the midpoint history formed from
\(D_0\)=P'. On the terminal interval {[}T,L{]} there is no
identity term from P', and integrating by parts puts its derivative on
the uniformly smooth source kernel in (27). Apply (14). We obtain
\[
 \|\bar G_i\|_{[T,L]}\le CeD^3(h^M+D^{m_0}).
\] The same bound holds for \(\bar R_i E_i^{mesh}\) on
{[}T,L{]}: the compact first term in (18) is tested against a smooth
source weight; for the integrated second term exchange integration order
to get \(d_i(x)[1/2+\int_x^y\bar R_i^{ker}(y,t)dt]\) as its weight. Every positive source
derivative hits the terminal kernel at t=x, not a rough intervening lag.
The zeroth norm is bounded. The gap moments apply because I precedes T.
This controls the real mesh error even though it can be large inside a
gap. All fixed moment orders here are available
(M=8,\(m_0\)=6).

The actual fixed point satisfies \[
 (2I+\mathcal A_i)G_i=- B_i^{hist}-E_i^{mesh}-E_i^{sm}.
\] Subtract the
midpoint equation and use the bounded inverse \(\bar R_i\),
(22),(25): \[
 \|G_i\|_{[T,L]}
 \le C[eD^3(h^M+D^{m_0})+e^3D^3+eD^5]
 \le C(\gamma+\gamma^3)D^5 .                                \tag{28}
\] The last inequality is precisely why the
amplitude (11) was chosen. This is the bound required for the actual
right collar cutoff.

Choose a fixed smooth cutoff \(\chi=1\) through
\(T\), \(\chi=0\) near \([L-l_+,L]\),
and freeze the geometry contrast as \(\chi G_i''\). For
\(f_c=1-\chi\), its removal has actual anchored double primitive
\[
 P_2(f_c G_i'')(y)
 = f_c(y)G_i(y)+\int_T^y[(y-x)f_c''(x)-2 f_c'(x)]G_i(x)dx .
\] This exact two-integration formula uses the zero
cutoff at T and no unproved terminal slope bound. Equation (28) then
bounds the removed primitive by C(γ+γ³)\(D^5\) on the
\emph{full horizon}. The exact physical primitive comparison of (3)
bounds the change of each modal reading due to cutoff by
\(C\eta_i(\gamma+\gamma^3)D^5\); both reference potentials will be unchanged.

Finally let \[
\begin{aligned}
 b^\pm&=\bar b\pm \chi G_M''/2,\qquad
 c^\pm=\bar c\pm \chi G_J''/2,\\
 A^\pm&=\sqrt{b^\pm},\quad r_{\rm rad}^\pm=\sqrt{b^\pm/c^\pm},\quad
 V^\pm=\frac{q_0^\pm-(r_{\rm rad}^\pm)''/r_{\rm rad}^\pm}{b^\pm}-\mu_0 .
\end{aligned}
 \tag{29}
\] These realize exactly all three
specified physical potentials after cutoff, because the same
\(V^\sigma\) is used for every species in each world. Both
collars are calibrated: the contrast vanishes before I and near the
right collar; the midpoint was exactly flat there. By (21) and
fixed-cutoff bounds the contrasts in b,c are small in
\(C^{2,1}\), so the composed positive geometry satisfies the
fixed caps. By (10),(16),(29), \(V^\sigma\) is continuous,
differs uniformly from the bounded midpoint carrier by
\(O(\gamma)\), and is within Vmax=1/2 with \(\mu_0+V^\pm\ge\mu_0/2\)
for sufficiently small fixed \(\beta_c,\gamma\). No differentiation of
this material field is required. Actual reference potentials, hence all
reference label zeros of \(D_0\), are untouched by the
cutoff.

Combining (22),(28) and this exact correction gives at every original
tag of its corresponding channel \[
 D_0=0,\qquad
 |D_i|\le C \eta_i(\gamma+\gamma^3)D^5\quad(i=M,J).
 \tag{30}
\] Select γ once
small enough for all prior slack and \(C\max(2,\Delta_*)(\gamma+\gamma^3)\le2\). Constants are
independent of γ in a fixed sufficiently small ball, n and the menus, so
this choice is noncircular. This handles the frozen
δ=\(D^5\) with no assumption on the distance between any
two time tags; even full observation of the terminal interval would not
identify these two worlds within that error budget.

\section{Curvature separation and minimax
consequence}\label{curvature-separation-and-minimax-consequence}

The leading geometric fourth derivative in (20) comes from
\(-\tfrac12(P_1 S_i^{mid})^{(4)}=-\tfrac12(S_i^{mid})'''\). At output y near \(y_*\),
\(\chi_J\) is one on all reflected source lags. Three y
derivatives of the carrier cosine introduce the leading Fourier factor
\(h^{-3}\); terms differentiating a slow geometric weight cost
one or more powers of h. The projected slow coefficient is the strictly
signed weight of Section 4.1. By (15), its complex integral has
magnitude ≥ce\(D^3\). Moving y by O(h) in the fixed output
neighborhood selects a phase with real magnitude ≥ half that lower bound
after accounting for the weight variation O(h e\(D^3\)).
Therefore the midpoint-projected leading curvature separation is
≥ce\(D^3\)/h³. The fixed-point error from the regular
smoothing fourth derivative costs O(eD), the smooth noncarrier midpoint
part costs O(e\(D^2\)), and the extra shifted fourth
derivative costs O(e³\(D^3\)). All are
o(e\(D^3\)/h³) under (11). Translation of the cutoff does
not affect the output since \(O<T\).

The lower geometry contrast derivatives are smaller: from anchoring,
\(\|G_i'\|\le C\gamma h^4\), \(\|G_i^{(4)}\|\le C\gamma h\); a one-sided or centered
Taylor finite-difference interpolation for \(G_i'\) at mesh
h gives \(\|G_i''\|\le C\gamma h^3\), \(\|G_i'''\|\le C\gamma h^2\). For instance Taylor
expand at four points spaced h and solve the fixed nonsingular
Vandermonde system for slopes; the third derivative remainder is bounded
by \(C\gamma h\cdot h^3\). These estimates also follow by the usual
one-dimensional derivative interpolation. They control all lower jets in
the physical scalar formula. The principal coefficient row
\((-3/b^2,2/(bc))\) perturbs from its midpoint by o(1) uniformly
because b,c contrasts tend to zero, and lower terms change by
\(O(\gamma h^2)\). Thus the actual Ricci sup difference on the target
satisfies \[
 \|S_{g^+}-S_{g^-}\|_{\infty,O_{\rm target}}
          \ge c eD^3/h^3=c\gamma h=c\gamma D^{11/12}
 \tag{31}
\] for sufficiently large n.~It is a
\textbf{sup} separation; the particular point found after the phase
choice may move within the fixed target. The separation is measured at
the stated target set.

For an arbitrary predetermined menu take the componentwise midpoint of
the two actual clean recorded lists. It lies within \(D^5\)
of each list by (30). Every deterministic estimator of this one and the
same vector of noisy observations incurs at least half the gap (31) in
one of the two physical worlds by the triangle inequality in sup loss.
Since the menu was arbitrary, the infimum over legal menus still obeys
(2). The finitely many coarse values of \(n\) require no
additional geometric construction. Choose a fixed integer \(N\) in
the large-budget regime just proved, and put
\(D_N=(N+1)^{-1}\). For \(n<N\), include each of the three
original lists in a legal list of at most \(N\) tags, keeping the
same horizon, prior and mass gap. Apply the large-budget construction
to this extended menu with noise \(D_N^5\), and restrict the resulting
two records to the original lists. Their discrepancies are at most
\(2D_N^5\le 2D^5\), and their curvature gap is at least
\(c_0D_N^{11/12}\ge (c_0D_N^{11/12})D^{11/12}\), since \(D\le 1\).
Taking the midpoint as before and decreasing the uniform constant once
proves (2) for every \(n\ge 1\). No adaptivity, derivative/tag multiplicity assumption,
frequency measurement or independent species-specific nuisance is
involved. The argument explicitly treats full lists on the actual
physical horizon, including all terminal tags. This completes the proof
of Theorem 1.

\section{Discussion and scope}\label{discussion-and-scope}

The lower bound (2), with actual scalar gap (31), is uniform over all
legal predetermined time lists for one fixed numerical prior and one
positive-noise slice. In particular, the ratio to the proposed scale
\(D+(\delta/\Delta)^{1/5}\) diverges at least as \(D^{-1/12}\). This
does not contradict the known-reference upper bound in
\cite{taoC}: its hypothesis removes precisely the unknown
material history used here. Nor does it obstruct identification from the
three full exact continuous traces.

The proof uses a particularly generous admissible numerical cap that
contains a local rank-zero profile. A different, sufficiently tight
prior may exclude that profile. The paper does not determine the sharp
full-prior power, the precise cap threshold, or optimized
nonuniform-menu rates at exact data. Noise monotonicity does not
transfer this positive-noise lower to zero noise. We make no claims
about adaptive measurements, hardware, or additional physical field
equations.

\subsection{Reproducibility}\label{reproducibility}

The clean source archive contains this editable manuscript and build
instructions. The separately retained research provenance includes
executable algebra checks. All continuum implications in this article use
analytical estimates, not numerical interpolation or simulations. Finite
checks reproduce the central determinant/ODE, reflected sign, curvature
principal row, moment/cutoff identities, scale arithmetic and free
transfer. The comparison is not an exhaustive literature-priority
search.

\paragraph{Use of AI.} This research was developed under the author's direction with extensive assistance from ChatGPT in mathematical research, proof development, manuscript preparation, and checking.
\paragraph{Contact.} \texttt{lintao\_mailbox@163.com} (ORCID: 0009-0004-1291-515X).


\begin{thebibliography}{9}
\bibitem{taoC}
L. Tao, Geometry and physical scalar curvature from three calibrated scalar-wave channels: Continuous and finite-record precision with an unknown continuous scalar potential, Hexagon 2612.09770v1 (2026), Theorem 5 and Sections 7--8. \url{https://hexagonmath.org/2612.09770v1}.
\bibitem{taoE}
L. Tao, Mode-resolved charged waves for separating stationary cylindrical geometry from matter: Exact rank, absolute-scale rulers and finite ramp tags, Hexagon 2612.09818v1 (2026), section on exact physical aliases. \url{https://hexagonmath.org/2612.09818v1}.
\bibitem{mikhaylov}
A. S. Mikhaylov and V. S. Mikhaylov, Boundary control method and de Branges spaces. Schr\"odinger equation, Dirac system and discrete Schr\"odinger operator, \emph{J. Math. Anal. Appl.} \textbf{460} (2018), 927--953. \url{https://arxiv.org/abs/1701.08424}.
\bibitem{liimatainen}
T. Liimatainen and L. Oksanen, Counterexamples to inverse problems for the wave equation, \emph{Inverse Problems and Imaging} \textbf{16} (2022), 467--479. \url{https://arxiv.org/abs/2101.10740}.
\bibitem{taoC05}
L. Tao, Weighted affine radial null focusing from three calibrated scalar-wave traces: Sharp deterministic recovery on a bare C2 metric prior, Hexagon 2612.09832v1 (2026). \url{https://hexagonmath.org/2612.09832v1}.
\end{thebibliography}
\end{document}